\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[margin=1.02in]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathcal F}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\uc}{c_{\mathrm{UC}}}

\title{Frequent elements in union-closed families\\via random prefixes and coupled unions}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Every finite union-closed family containing a nonempty set has an
element in more than $38.4521\%$ of its members. We prove a strict
lower bound for the infimum of the maximum frequency over all such families.
Exact regularization reduces the problem to families whose elements all
have the same frequency. The closure of their common frequencies is
the interval from the optimal universal bound to one. For a regular
family we compare two observations of one bit of a uniform random member. Its early conditional probability is the mean of its later
conditional probability. Stopping a random coordinate order lets us
sum this identity over bits while using union closure both before and
after the stop. Two explicit responses suffice on the high-entropy
coordinates. On the low-entropy coordinates a clipped conditional moment controls
the loss from taking the independent union.

Independently, we prove that Sawin's question about strict entropy
increase under a coupling is equivalent to Frankl's conjecture. The
equivalence holds at every frequency threshold up to one half.
We have formalized the universal frequency bound, the regularization theorem,
and the coupling equivalence in Lean~4.
\end{abstract}

\section{Introduction}
Choose a set uniformly from a finite family $\F$ closed under unions.
Frankl's conjecture asks whether some element is present with probability
at least $1/2$, provided the family has a nonempty member. Write
\[
 p(\F)=\max_{i\in\bigcup\F}
       \frac{|\{A\in\F:i\in A\}|}{|\F|},\qquad
 \uc=\inf_{\F}p(\F).
\]
The power set of any nonempty finite set has frequency $1/2$ in every
coordinate. The difficulty is to give a lower bound uniform in both
the number of coordinates and the size of the family. All logarithms are natural
unless a base is indicated.

\begin{theorem}\label{th:main}
Let $L=\log 2$, let $r$ be the unique root in $(0,1)$ of
\[
 (1-r)\log(1-r)+r\log(1+r)=0,
\]
and put $c_*=\tfrac12-(1-r)\log(1+r)/(2L)$. Then
\[
                  \uc>c_*+0.001636
                     =0.384521259966797796\ldots .
\]
\end{theorem}

Why should taking a union tell us how often a single element occurs?
Take two independent uniform members. At a rare element, their union gives us two
chances to see a one. If the resulting bits together carry more information
than one uniform member, the union would need more than $|\F|$ possible
values. Closure rules this out. The difficult word here is
\emph{together}: the contribution of one bit depends on what the earlier
bits of the two rows have already revealed.

\subsection*{Where the previous bounds stop}
Gilmer used independent rows to prove the first absolute bound, $0.01$
\cite{Gilmer}. The sharp independent-union estimate reaches
$(3-\sqrt5)/2=0.381966\ldots$ \cite{AHS,Chase,Sawin}. Sawin's dependent
coupling and Yu's optimization showed how to improve the independent
case \cite{Sawin,Yu}. Liu drew two rows independently conditional on a
common random variable. This gives a strict improvement over
$0.3823455$; the value near $0.382709$ in his optimization used
additional numerical hypotheses \cite{Liu}.

Jiang obtained $0.38288525$ \cite{Jiang}. Costa and Sadhu obtained
$0.3828852549667978$ and identified $c_*$ as a ceiling for their
mean-weighted local inequality \cite{Costa}. Bhattacharjee and
Bhattacharya attained that ceiling and obtained a positive correction
of order $|\F|^{-2}$ \cite{BB}. In our fixed-trace estimate the
correction is of order $1/\log|\F|$ when $p(\F)\le2/5$. Both
corrections shrink with family size. Theorem~\ref{th:main} improves
the limiting constant itself.

The closest comparison for the size-independent gain is with
Sadhu and Ursin \cite{SU}. They applied the entropy bound inside a
fibre, peeled low-entropy coordinates, and averaged over subsets of
the rest. Their covariance estimate gives $c_*+0.000092$. We use
their fibre observation, peeling procedure and baseline response.
Our random cut keeps track of \emph{when} a bit is observed: its rank
determines the relative weights of its early and late contributions.
This leaves a one-dimensional concave function whose integral controls
all finite family sizes.

Quantavane's research announcement \cite{Quantavane} reports
$c_*+0.000290$. It too uses a common random order, a Cauchy--Schwarz
estimate on low-entropy fibres, and constraints on the moments of a
coordinate law. Our certificate specifies two potentials for the
early and late observations, permits a separate choice of response at
each coordinate, and retains a squared gain in the fibre. The increments
in Theorem~\ref{th:main} over the Sadhu--Ursin bound and the Quantavane
announcement are $0.001544$ and $0.001346$, respectively.

\subsection*{How the argument fits together}
\paragraph{Reduction to a common frequency.}
Call a family \emph{regular} if all elements of its union have the same
frequency, and \emph{separating} if distinct elements have distinct
incidence columns. Regular families have been studied through their
incidence codes \cite{Geb}. The following approximation connects them
to the infimum over arbitrary families.
\begin{theorem}\label{th:regular}
The closure of the common frequencies of finite separating regular
union-closed families with a nonempty member is $[\uc,1]$.
More precisely, for every finite union-closed family $\F$ with a
nonempty member and every $b\in[p(\F),1]$, there is a sequence of
such separating regular families whose common frequencies tend to $b$.
\end{theorem}

Here is the consequence we need. To prove $\uc>b$ for $0<b<1$, it
suffices to rule out an open interval about $b$ as a common frequency
of regular families. Indeed, if $\uc\le b$, then $b$ belongs to the
closure in Theorem~\ref{th:regular}. Thus the entropy argument can fix
a regular family and use a single absence mean $s$ throughout. Its
task is to exclude $s$ near $1-b$.

Appendix~\ref{app:regular} proves the reduction. Independent copies
with rare markers raise lower column frequencies by tunable amounts.
Several OR readings of each original bit make almost every input row
recoverable, so uniform counting on the image preserves the calibrated
frequencies up to an exponentially small error. An intersection-closed
collection of missing sets then corrects the integer counts exactly.

\paragraph{From two elements to a whole order.}
Consider the number of possible completions of a \emph{fixed}
trace. If a trace occurs in $M$ rows, at most $M$ completions are available
to a union with that trace. One high-frequency element yields a
positive correction. A second element, chosen inside the fibre avoiding
the first, doubles its leading coefficient. Specifically, for
$p=p(\F)\le2/5$ we obtain
\[
 (p-c_*)\log |\F|\ \ge\ 2(1-c_*)p(1-p)\log((1-p)/p).
\]
Section~\ref{sec:fixed} derives the fixed-trace inequality from the
entropy budgets of Section~\ref{sec:budgets}. Appendix~\ref{app:two}
gives the two-element calculation. For $p$ in this range, the right
side is bounded independently of $|\F|$.
To reach a universal improvement we must collect gains on the scale
of the entropy of the entire family. Section~\ref{sec:prefix} sets
aside a low-entropy tail and orders the remaining coordinates uniformly
at random. We stop at a random prefix of this core and apply union
closure inside the resulting fibre. For each bit beyond the cut, its
early posterior is the conditional mean of its late posterior. Averaging
over the cut turns this relation into an inequality about rank.

\paragraph{How much does one coupling recover?}
For independent rows, the loss in one bit is an inner product. That
identity explains why the same deficit can pay for entropy at an
earlier prefix. A second coupling, driven by one fair sign per bit,
lets us shape the probability of joint absence. One response follows a circular arc over an interval of posteriors.
The other interpolates between finitely many pairs of response values
and certified entropy amplitudes.
Both preserve the law of each input row. The choice can depend on the
coordinate's whole posterior distribution. Section~\ref{sec:geometry}
constructs these responses for the core. The arc response also gives
a squared gain inside each prefix fibre. Section~\ref{sec:tail} uses
the early conditional mean to control the independent-union loss on
the tail. Section~\ref{sec:assemble} combines the positive rank
average on the core with a positive coefficient for the tail entropy,
excluding an open interval of common frequencies as required by
Theorem~\ref{th:regular}.

Section~\ref{sec:comparisons} compares the responses at a common
mean. The strict margins in that comparison give frequency bounds
by the same regularization theorem. The final section addresses a separate
question of Sawin \cite[Question~9]{Sawin}: we prove that a positive
answer is equivalent to Frankl's conjecture.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm, block/.style={draw=black!55,rounded corners=2pt,
 align=center,text width=4.8cm,minimum height=.94cm,inner sep=4pt,font=\small},
 edge/.style={-{Stealth[length=2mm]},draw=black!75},font=\small]
\node[block] (budget) at (0,5.3) {\textbf{Entropy budgets}\\whole family and prefix fibres};
\node[block] (kernel) at (6.5,5.3) {\textbf{Independent-union deficit}\\kernel identity \eqref{eq:kernel}};
\node[block] (cut) at (0,3.15) {\textbf{Random cut}\\Lemmas~\ref{lem:mart} and~\ref{lem:rank}};
\node[block] (gain) at (6.5,3.15) {\textbf{Response bounds}\\Lemma~\ref{lem:transfer}, Proposition~\ref{prop:local}};
\node[block] (core) at (0,1.1) {\textbf{Core}\\positive rank average, \eqref{eq:twoavg}};
\node[block] (tail) at (6.5,1.1) {\textbf{Tail}\\clipped moment, Lemma~\ref{lem:clip}};
\node[block,text width=5.2cm] (main) at (3.25,-.9)
  {\textbf{Common-mean exclusion}\\positive margins near $s_0$};
\node[block,text width=5.2cm,draw=black,thick] (bound) at (3.25,-3.0)
  {\textbf{Universal frequency bound}\\Theorem~\ref{th:main}};
\draw[edge] (main)--node[right,font=\small]{regularization (Theorem~\ref{th:regular})}(bound);
\draw[edge] (budget)--(cut); \draw[edge] (kernel)--(gain);
\draw[edge] (cut)--(core); \draw[edge] (gain)--(core);
\draw[edge] (kernel.east) -- ++(.46,0) |- (tail.east);
\draw[edge,preaction={draw=white,line width=3pt}] (cut)--(tail); \draw[edge] (core)--(main);
\draw[edge] (tail)--(main);
\end{tikzpicture}
\caption{The entropy calculation on a regular family and its transfer to the
universal bound. The core and tail
estimates apply to disjoint sets of coordinates. The fixed-trace bound
explains the choice of a random cut.}\label{fig:proof}
\end{figure}

The Lean 4 proofs and the numerical verification materials are available
at \url{https://github.com/Galuisss/frankl-verification}. The repository
contains formal proofs of the universal bound and the Sawin equivalence,
together with the rational certificates for the numerical estimates. Its numerical checker uses the input tables and fixed planes
distributed with the code.

\section{Two entropy comparisons on the same family}\label{sec:budgets}
Put $h(x)=-x\log x-(1-x)\log(1-x)$,
with $0\log0=0$. Denote Shannon entropy by $H$. We use the chain
rule, the facts that conditioning reduces entropy and that entropy on
$N$ points is at most $\log N$, and Jensen's inequality.
For the universal bound we take $\F$ regular, as permitted by
Theorem~\ref{th:regular}, and write $s$ for its common absence
frequency. The chain-rule comparisons apply to any finite family and
will also be used inside fibres. One representative of each distinct
nonempty incidence column suffices to distinguish the rows, even if
the original ground set is infinite.

Write $A$ for the \emph{absence} vector of a uniform member.
Union of members is coordinatewise multiplication of their absence
vectors. Fix a coordinate order. At position $i$ put
\[
 X_i=\Prob(A_i=1\mid A_{<i}),\quad P_i=\mathcal L(X_i),\quad
 e_i=\E h(X_i).
\]
In the regular family every $P_i$ has mean $s$. The chain rule gives
$H=\log|\F|=\sum_i e_i$. With independent samples the local
conditional entropy of their product bit, given both input prefixes,
is $U_i=\int h(xy)\,dP_i(x)dP_i(y)$.

For example, the three rows $\{1\},\{2\},\{1,2\}$ have common
absence frequency $s=1/3$. Reveal element 1 first. The posterior
absence probability of element 2 is zero if element 1 is absent,
and $1/2$ otherwise. Thus $\E X_2=s$, yet
$e_2=(2/3)\log2$. For two independent rows the product posterior
is $1/4$ with probability $4/9$ and zero otherwise.
Hence $U_2=(4/9)h(1/4)$. Regularity fixes the mean while leaving
the conditional law free to change as bits are revealed.

For a second sampling rule choose for each position an admissible
response $0\le f_i(x)\le\min(x,1-x)$. At step $i$ draw a fresh fair
sign $\sigma_i$ shared by both rows. In a row with posterior $x$, draw
the next bit with probability $x+\sigma_i f_i(x)$ of absence, using
private independent randomness. Averaging over the new sign recovers
the original one-row transition. Conditional on all \emph{past} signs
$Z$, the two prefixes are independent with a common law. Their
posteriors have conditional law $P_{i,Z}$ and marginal law $P_i$.
Thus the local conditional entropy of the output bit, given both
prefixes and $Z$, is
\[
 V_i=\E_Z\!\iint h(I_{f_i}(x,y))\,dP_{i,Z}(x)dP_{i,Z}(y),
 \qquad I_f(x,y)=xy+f(x)f(y).
\]
The output prefix is determined by the two input prefixes. Applying
the chain rule to each output and using union closure gives
\begin{equation}\label{eq:global}
                    \sum_i U_i\le H,\qquad \sum_i V_i\le H .
\end{equation}
The responses may be chosen using the order and the laws $P_i$ before
any rows are drawn. This freedom will let us choose the most effective
of the available lower bounds at each coordinate.

Put $m=1-c_*$ and $q=2m-1$. At a single coordinate suppress the
subscript and call $g=U+qV-2se$ the local entropy gain. In the regular family the same $s$ enters each term. For any $\lambda,\mu\ge0$,
\begin{equation}\label{eq:budget}
 \sum_i B_i\le0,\qquad
 B_i=\lambda(U_i-e_i)+\mu g_i-2\mu(m-s)e_i .
\end{equation}
Indeed $1+q=2m$, so this is a nonnegative combination of
\eqref{eq:global}.

There is another copy of the entropy budgets at every prefix. Let
$Y$ be the trace on a prefix $S$ and fix $y$ with $\Prob(Y=y)>0$.
Conditional on this trace, the remaining bits are uniform on the
fibre. The union of two rows with trace $y$ also has trace $y$, so
the fibre is union-closed. For $i\notin S$ put
$a_i(y)=\E[X_i\mid Y=y]$ and $e_{i,y}=\E[h(X_i)\mid Y=y]$.
Run both sampling rules afresh on this fibre. Denote their local
output entropies by $U_{i,y}$ and $V_{i,y}$ and define the fibre gain by
\[
             g_{i,y}=U_{i,y}+qV_{i,y}-2a_i(y)e_{i,y}.
\]
Adding the two fibre budgets with weights $1$ and $q$ gives
\begin{equation}\label{eq:fiber}
  \sum_{i\notin S}\bigl((a_i(y)-m)e_{i,y}+g_{i,y}/2\bigr)\le0 .
\end{equation}
At the random trace write $a_i=a_i(Y)$. Regularity gives $\E a_i=s$.
Within a fixed fibre the early means $a_i(y)$ can differ, so
\eqref{eq:fiber} retains them inside the sum. We next construct
a gain whose lower bound can also be kept inside this sum.

\subsection{The cost of independence}
Define the independent-union deficit
\[
 D(x,y)=xh(y)+yh(x)-h(xy).
\]
Expanding $-(1-x)\log(1-x)$ as $x-\sum_{k\ge2}x^k/[k(k-1)]$
gives a Hilbert-space representation
\begin{equation}\label{eq:kernel}
 D(x,y)=\langle v(x),v(y)\rangle,\qquad
 v_k(x)=\frac{x-x^k}{\sqrt{k(k-1)}}\quad(k\ge2),\qquad
 U=2se-\|\E v(X)\|^2 .
\end{equation}
The expansion is uniform on the closed square by comparison with
$\sum_{k\ge2}1/[k(k-1)]=1$. The sign and the size of the loss are
now explicit. Write $D_x=D(x,x)$.

To recover the local bound at $c_*$ we use the response of
Sadhu--Ursin \cite{SU} and write
\[
 \tau=\frac{1/2-r^2}{r^2(1-r)^2},\quad f_0(x)=\sqrt\tau\,x(1-x),
 \quad u(x)=x^2+f_0(x)^2,\quad \phi(x)=\sqrt{h(u(x))/L}.
\]
The root satisfies $0.69090773872540775<r<0.69090773872540776$ and
$0<\tau<1/2$. Indeed the negative of the defining function is strictly
concave, has value zero and right derivative one at zero, and tends to
$-L$ at one. Substitution at the two rational endpoints brackets the
interior root.
Write $t=\E\phi(X)$. The two baseline comparisons are $D_x\le qh(u(x))$ and
$h(I_{f_0}(x,y))\ge L\phi(x)\phi(y)$
(Appendix~\ref{app:local}). Consequently
$\|\E v\|^2\le qL t^2$ by the triangle inequality, while conditional
independence given the past signs gives $V_0\ge L t^2$ by Jensen.
Thus $g_0\ge0$ for every posterior law. In particular this local
estimate applies with the conditional mean in any given fibre. These inequalities use the
Sadhu--Ursin response. The representation \eqref{eq:kernel} gives us
access to the size of its residual as well as its sign.

\section{The gain from a fixed trace}\label{sec:fixed}
Here let $\F$ be any finite union-closed family with a nonempty member.
The estimate tracks the size of this particular family. Fix some
coordinates $S$. Let $P$ be the trace law of the
\emph{presence} set on $S$ and $R$ the law of the union of two
independent such traces. Write $N=|\F|$, $p=p(\F)$ and
\[
             G_S=\sum_{P_z>0}(P_z-R_z)\log P_z .
\]
This quantity measures the decrease in the
expected log size of a trace fibre when its address changes from an
input trace to a union trace.

\begin{proposition}\label{prop:fixed}
For every $S$, one has
$(p-c_*)(\log N-H(P))\ge mG_S$. In particular, if $p\le2/5$,
\begin{equation}\label{eq:twobits}
        (p-c_*)\log N\ge 2m\,d_1(p),\qquad
        d_1(t)=t(1-t)\log((1-t)/t).
\end{equation}
\end{proposition}
\begin{proof}
Generate the two input traces independently in both protocols. In
the remaining coordinates use independent rows in one protocol and
the response $f_0$ in the other. Conditional on past signs the
row prefixes are still independent and identically distributed.
The local estimate $g_0\ge0$ just proved gives a lower bound
$2(1-p)(\log N-H(P))$ on the combined conditional output entropies.
Both output traces have law $R$. Given $z$, an output has at most
$NP_z$ possible completions. The upper bound is therefore
$(1+q)\sum R_z\log(NP_z)$. Rearranging proves the first assertion.
In particular the empty trace gives $p\ge c_*$ for $N>1$.

For a single element of frequency $p$ the gain $G_S$ is exactly
$d_1(p)$. To get a second contribution, look inside the fibre that
avoids this element. It is large enough to contain a nonempty member,
so another element has conditional frequency at least $c_*$ there.
The two elements can be correlated. Appendix~\ref{app:two} shows that
the departure of their four trace probabilities from product form
costs at most $4(p-c_*)/5$ in the estimate $G_S\ge2d_1(p)-4(p-c_*)/5$.
The entropy of the two-bit trace absorbs this cost, giving
\eqref{eq:twobits}.
\end{proof}

The correction in \eqref{eq:twobits} decays like $1/\log N$.
The guaranteed gain from these two bits stays bounded while the
entropy of the family can grow without bound. In the universal estimate the
number of observations instead grows with the family.

\section{What an earlier prefix remembers}\label{sec:prefix}
Return to the regular family of common absence mean $s$.
Fix a threshold $z$ (we will use $z=0.17$). Starting with all coordinates, remove any bit whose
entropy conditional on all other bits still present is less than $z$.
Let $G$ be the set left when this stops. Order $G$ uniformly at random
and append the removed coordinates in reverse removal order, denoting
this final segment by $T_{\rm low}$. Every position of $G$ has
$e_i\ge z$, since revealing fewer coordinates can only raise conditional
entropy. At a removed position its predecessors are exactly the other
bits present when it was removed, so $e_i<z$. We call $G$ the core.

Let $n=|G|$. Independently choose $K$ uniformly in $\{0,\ldots,n\}$
and take the first $K$ positions as the early prefix $S$. For a given
order, cut, and coordinate beyond it, write $Y=A_S$, $X=X_i$ and
$a=\E[X\mid Y]$. Suppose a response earns $g\ge(\E B(X))^2$ on every posterior law,
for some fixed nonnegative function $B$. The simplest instance takes $f_0$ and $B=0$. Section~\ref{sec:geometry} will give a
positive amplitude. Use the chosen response afresh in every fibre. By
\eqref{eq:fiber}, the sum over remaining
bits of
\begin{equation}\label{eq:fcontrib}
              \E[(a-m)h(X)]+\tfrac12\E[(\E[B(X)\mid Y])^2]
\end{equation}
is at most zero. Its second term is at least $(\E B(X))^2/2$.
The first term couples an early mean with a late entropy. The identity $a=\E[X\mid Y]$ constrains the two factors even
when their unconditional means alone give little information.

The kernel reveals a direct link between the two budgets. Concavity
gives $h(x^2)\ge xh(x)$ and hence $D_x\le xh(x)$. In the fibre,
conditional Cauchy--Schwarz gives
$\E[\sqrt{Xh(X)}\mid Y]\le\sqrt{a\,\E[h(X)\mid Y]}$. Squaring
after averaging once more yields
\[
  2se-U=\|\E v\|^2
  \le (\E\sqrt{Xh(X)})^2
  \le \E[a h(X)] .
\]
The first quantity is precisely the loss from taking independent
unions. The last occurs with a positive sign in the fibre inequality.
This explains why observing an early prefix can help even for a bit
revealed much later. Section~\ref{sec:tail} sharpens this comparison
when $e$ is small.

To sum the mixed term over cuts, we want one function of the early
posterior and one of the late posterior. A multiple of $X-a$ may
be added at no cost when the multiplier is chosen at the early
observation. The following lemma turns this freedom into a pair of
one-variable functions.

\begin{lemma}[Two observations of one bit]\label{lem:mart}
Choose nodes $0=a_0<\cdots<a_k=1$ and real numbers $F_j,k_j$. Set
\[
 N(x)=\min_j\{(a_j-m)h(x)-F_j-k_j(x-a_j)\}.
\]
For $a=(1-v)a_j+va_{j+1}$ put
\[
 E(a)=(1-v)F_j+vF_{j+1}
       +v(1-v)(a_{j+1}-a_j)(k_j-k_{j+1}).
\]
Whenever $a=\E[X\mid Y]$, one has
$\E[(a-m)h(X)]\ge\E E(a)+\E N(X)$.
\end{lemma}
\begin{proof}
At each node the definition gives a lower bound for
$(a_j-m)h(x)$. Interpolate the bounds at the adjacent nodes.
The right hand side becomes
$E(a)+N(x)+[(1-v)k_j+vk_{j+1}](x-a)$. The last term has zero
expectation conditional on $Y$.
\end{proof}

The two functions have different roles. $N$ is evaluated on the actual
late posterior whenever the cut precedes the bit. For $E$ we can
evaluate the early posterior of a uniformly chosen remaining bit by
looking at the very next bit, whose late posterior is precisely that
early posterior. For a fixed order $\pi$ of the core, write
\[
 X_{\pi,j}=\Prob(A_{\pi(j)}=1\mid A_{\pi(1)},\ldots,A_{\pi(j-1)}),
 \qquad P_{\pi,j}=\mathcal L_A(X_{\pi,j}).
\]
Here only the uniform member $A$ is random. Put
$w_j=(n-j+1)/(n+1)$ for $1\le j\le n$.
The cut precedes position $j$ with probability $j/(n+1)=1-w_j$.
Given $K=j-1$ and the revealed coordinate indices, the next index
is uniform over $n-j+1$ choices. Hence the sum of $E(a_i)$ over
the remaining core equals, \emph{in expectation}, $n-j+1$ times
the next-bit value of $E$. Since $K=j-1$ has probability $1/(n+1)$,
the expected sum of the early and late potential terms over the cut
and the order is
\[
 \E_\pi\sum_{j=1}^n
 \int \bigl[w_j E(x)+(1-w_j)N(x)\bigr]\,dP_{\pi,j}(x).
\]
For a core of size three, the empty cut has probability $1/4$.
On that event the first bit represents all three remaining early
posteriors in expectation, giving its early weight $3/4$. Its own
late posterior is used only on that event, giving late weight $1/4$.

Combine this accounting with \eqref{eq:budget} and \eqref{eq:fcontrib}.
Suppose $G(P)$ is a local lower bound for the gain that a global protocol
can realize, uniformly over its previous shared signs. For a law $P$ with mean $s$ and $e\ge z$, define
\begin{align}
 J(w,P)={}&\lambda(U-e)+\mu G(P)-2\mu(m-s)e \notag\\
          &+\E[w E(X)+(1-w)N(X)]+\tfrac{1-w}{2}(\E B)^2,
          \label{eq:J}\\
 J_*(w;s)={}&\inf_{P:\ \E X=s,\ \E h(X)\ge z} J(w,P). \notag
\end{align}
For each fixed $\pi$ and $j$, $P_{\pi,j}$ has mean $s$ and
$\int h\,dP_{\pi,j}\ge z$. Evaluate all terms of $J$, including
$U$ and $(\E B)^2$, with this law. The averaged core contribution
is therefore at least
\[
 \E_\pi\sum_{j=1}^n J(w_j,P_{\pi,j})
 \ \ge\ \sum_{j=1}^n J_*(w_j;s),
\]
where the inequality holds term by term before averaging over $\pi$.
For fixed $P$ the expression in
\eqref{eq:J} is affine in $w$. Taking the infimum over the same
class of laws at every rank gives a concave function of $w$.
A lower bound for its integral can retain positive contributions
that offset losses elsewhere in the same order.

\begin{lemma}[Integrating the ranks]\label{lem:rank}
If $n>0$ and $J_*(j/k;s)\ge l_j$ for $0\le j\le k$, then
\[
 \frac1n\sum_{j=1}^n J_*(w_j;s)\ge
 \int_0^1 J_*(w;s)\,dw
 \ge\frac{l_0+2\sum_{j=1}^{k-1}l_j+l_k}{2k}.
\]
\end{lemma}
\begin{proof}
Choose one of $n$ independent uniform points of $[0,1]$ uniformly at
random. It is uniform and has conditional mean
$j/(n+1)$ given rank $j$. Indeed the $n+1$ spacings have equal means by symmetry of
their uniform distribution on the simplex. Apply conditional Jensen
and average over the rank. The $w_j$ are the same means in reverse
order. Concavity also puts the graph above each chord between
successive nodes.
\end{proof}

\section{Designing a coupling for each posterior law}\label{sec:geometry}
The core argument uses one lower bound for $g$ that survives
conditioning on a fibre and another that recovers entropy where the
first bound is small. Marginalizing
over the shared sign preserves a row for any admissible response.
The design question is which response gives a large entropy of the
union when both rows have uncertain bits. An amplitude depending
on a single posterior is particularly valuable, since its square
continues to give a lower bound after conditioning on a trace.
\begin{lemma}\label{lem:transfer}
If $B\ge0$ and $q h(I_f(x,y))-D(x,y)\ge B(x)B(y)$ for all $x,y$,
then $g\ge(\E B(X))^2$ for every mixture of conditional product laws permitted by the protocol.
\end{lemma}
\begin{proof}
Convexity gives
$\|\E v(X)\|^2\le\E_Z\|\E[v(X)\mid Z]\|^2$.
The latter expression is the conditional-product average of $D(x,y)$.
With \eqref{eq:kernel}, the assumed inequality gives
$g\ge\E_Z(\E[B(X)\mid Z])^2\ge(\E B(X))^2$.
\end{proof}

A diagonal input $(x,x)$ has one full bit of output entropy exactly when
$x^2+f(x)^2=1/2$. This suggests choosing a response on the circle
whenever it is feasible. Define the \emph{calibrated} response $f_c$ to equal
$x$ on $[0.4,0.5]$, $\sqrt{1/2-x^2}$ on $(0.5,0.67]$, and $f_0(x)$
elsewhere. Its diagonal improvement is recorded by
\[
 A(x)=0.58\bigl(\sqrt{h(I_{f_c}(x,x))/L}-\phi(x)\bigr),\qquad
 d(x)=qL\phi(x)-D_x/\phi(x)
\]
with $d(0)=d(1)=0$. In the modified band $u(x)\le I_{f_c}(x,x)
\le1/2$, and hence $A\ge0$.

The \emph{arc response} $f_a$ extends the circle rule to all of
$J=[0.57,0.695]$, using $f_c$ elsewhere. For $x\in J$ the vector
$(x,f_a(x))$ has squared norm $1/2$. Define
\begin{equation}\label{eq:amplitude}
 B(x)=
 \begin{cases}
  \sqrt{qL-D_x},&x\in J,\\
  \sqrt{\phi(x)(d(x)+2qL A(x))},&x\notin J.
 \end{cases}
\end{equation}
All three responses above are admissible. For the circle rule,
$1/2-x^2\le x^2$ and $1/2-x^2\le(1-x)^2$ throughout its range.

\begin{proposition}\label{prop:local}
On $[0,1]$, $0\le d\le qL\phi$ and $h\le0.8\phi+0.0675$.
The calibrated response satisfies
\begin{equation}\label{eq:calibrated}
 h(I_{f_c}(x,y))\ge L(\phi_x\phi_y+\phi_x A_y+A_x\phi_y),
\end{equation}
where subscripts denote evaluation. The arc response satisfies
\begin{equation}\label{eq:arc}
  qh(I_{f_a}(x,y))-D(x,y)\ge B(x)B(y).
\end{equation}
On $J^2$ the right side can be replaced by $(B(x)^2+B(y)^2)/2$.
\end{proposition}

Here is the reason for the stronger assertion on the arc. Put
$f=f_a$ and $I=I_f(x,y)$. For $x,y\in J$,
\[
 \tfrac12-I=\tfrac12(x-y)^2
       \left(1+\left(\frac{x+y}{f(x)+f(y)}\right)^2\right).
\]
Binary entropy has zero slope at $1/2$. Its loss $L-h(I)$ is
therefore of order $(x-y)^4$, whereas the independent kernel supplies
the energy $\|v(x)-v(y)\|^2$ of order $(x-y)^2$.
Appendix~\ref{app:local} checks on the entire arc that
\[
                  q(L-h(I))\le\tfrac12\|v(x)-v(y)\|^2 .
\]
Polarization gives the assertion, including equality on the diagonal.
The appendix also proves the estimates on the rest of the square.

\paragraph{The two-point example.}
If $P=(1-\alpha)\delta_0+\alpha\delta_c$, $c\in J$, the arc
protocol earns at least $\alpha^2(qL-D_c)$. With a trivial shared
history it earns exactly this amount. At $c=r$, the identity
$D_r=(1-r)\log(1+r)=qL$ shows why the baseline comparison can be tight despite positive input entropy.
At $c=0.62$, the same expression $qL-D_c$ exceeds $0.00509$. The
content of \eqref{eq:arc} is that a mixture of different nonzero
values still earns the square of their mean amplitude. By
Lemma~\ref{lem:transfer}, this holds inside each conditioned fibre
as well as on the original coordinate.

\subsection{A second response, chosen one coordinate at a time}
Write $t=\E\phi(X)$ and $P_0=qLt^2-\|\E v(X)\|^2$. Weighted
Cauchy--Schwarz gives
\begin{equation}\label{eq:residual}
  P_0\ge t\E d(X),\qquad U=2se-qLt^2+P_0,
\end{equation}
since $\|\E v(X)\|^2\le t\E[D_X/\phi(X)]$. The quotient is zero
at both endpoints.

There is a simple way to design a different response that works well
over a range of two-point examples. Take points $(x_j,f_j)$ and
nonnegative amplitudes $T_j$ satisfying
$h(x_i x_j+f_i f_j)\ge L T_iT_j$ for every pair. Linearly interpolate
both $f_j$ and $T_j$. To verify the resulting inequality at $x,y$,
round each input independently to adjacent nodes with barycentric
probabilities. The new inner product has mean $xy+f(x)f(y)$.
Concavity of $h$ and independence of the roundings give
$h(I_f(x,y))\ge LT(x)T(y)$. Admissibility is preserved by interpolation.
The table in Appendix~\ref{app:rank} is designed around the tangent
to $x^2+f^2=1/2$ at $x=0.645$. On the unclipped tangent,
\[
 f(x)=\frac{1/2-cx}{\sqrt{1/2-c^2}}
 \quad\Longrightarrow\quad
 I_f(x,y)=\tfrac12+\frac{(x-c)(y-c)}{1-2c^2}.
\]
The tangent trades exactness along the whole diagonal for exactness
when either input equals $c$. Thus every partner on the tangent gives one bit when $x=c$. Conditional
averaging for the table gives $V_t\ge L(\E T)^2$. The two lower bounds used on the core are therefore
\begin{equation}\label{eq:choices}
       G_t(P)=P_0+qL\big((\E T)^2-t^2\big),\qquad
       G_a(P)=(\E B)^2 .
\end{equation}
The table response is useful on the original row law. The arc response
also works inside each fibre by Lemma~\ref{lem:transfer}. Choose the
global response before sampling, using $G(P)=\max(G_t(P),G_a(P))$.
The choice depends only on the one-row posterior law, so it is valid
for every shared history produced by earlier choices.

\section{Paying for the low-entropy coordinates}\label{sec:tail}
A removed coordinate always lies beyond the cut. Its entropy may be
arbitrarily small, so we seek a contribution proportional to $e$.
The next inequality retains the early mean $a$ even in this regime.

\begin{lemma}[Clipped conditional moment]\label{lem:clip}
Let $X\in[0,1]$, $s=\E X$, $e=\E h(X)$ and $a=\E[X\mid Y]$.
For $K>0$ and $b_K(x)=\min(\sqrt{xh(x)},K h(x))$,
\[
       (\E b_K(X))^2\le(1-s+K^2e)\,\E[a h(X)] .
\]
\end{lemma}
\begin{proof}
Put $B_Y=\E[b_K(X)\mid Y]$, $e_Y=\E[h(X)\mid Y]$ and
$T_Y=\E[b_K(X)^2/h(X)\mid Y]$, assigning zero to a zero-over-zero
quotient. Conditional Cauchy--Schwarz gives $B_Y^2\le T_Y e_Y$,
and $T_Y\le a$. Thus $B_Y^2/(ae_Y)\le1-a+T_Y$, since
$T_Y/a\le1-a+T_Y$ for $0<a\le1$. Put the quotient equal to zero
where $ae_Y=0$, since then $B_Y=0$. Apply Cauchy--Schwarz to
$\E[(B_Y/\sqrt{ae_Y})\sqrt{ae_Y}]$ and use $\E T_Y\le K^2e$.
\end{proof}

Take $K=3/2$. The univariate comparison proved in
Appendix~\ref{app:local} is
\begin{equation}\label{eq:tailscalar}
 \sqrt{6.5D_x}\le \frac{b_K(x)}{2\sqrt{0.835}}
              +\sqrt{\tfrac34\,3.7q h(u(x))}.
\end{equation}
For $1-s\le0.385$ and $e\le0.2$, the factor in
Lemma~\ref{lem:clip} is at most $0.835$. Average \eqref{eq:tailscalar},
use $\|\E v\|\le\E\sqrt{D_X}$, and apply Cauchy--Schwarz with the
unit vector $(1/2,\sqrt3/2)$. The result is
\[
       6.5\|\E v\|^2\le\E[a h(X)]+3.7qL t^2 .
\]
Use the baseline response $f_0$ in the global budget on these coordinates.
Since $g_0\ge P_0=qLt^2-\|\E v\|^2\ge0$, if $\mu\ge3.7$ and
$0\le\lambda\le2.8$ we get
\[
       \E[a h(X)]-\lambda\|\E v\|^2+\mu g_0\ge0 .
\]
Adding \eqref{eq:fcontrib} to $B_i$ now contributes at least
\begin{equation}\label{eq:tailmargin}
               \bigl[\lambda(2s-1)-m-2\mu(m-s)\bigr]e .
\end{equation}
This uses the same fibre inequality as in the core. Only the way
we lower-bound it has changed.

\section{Assembling the bound}\label{sec:assemble}
Put $s_0=m-0.001636$ and take
\[
                    \mu=3.917801,\qquad \lambda=2.73024 .
\]
The coefficient in \eqref{eq:tailmargin} is greater than $0.00063556$
at $s=s_0$. For the core, use the two responses in \eqref{eq:choices}. At the
49 nodes $w=j/48$ the interval calculation of Appendix~\ref{app:rank}
gives node bounds whose trapezoidal mean, after rounding down, is
\begin{equation}\label{eq:twoavg}
                \frac{4291}{960000000}>4.46\cdot10^{-6}.
\end{equation}
Late positions contribute a negative allowance (Figure~\ref{fig:ranks}).
The gain at earlier positions more than offsets it. At each rank the
bound holds for every eligible law with the given mean, so the law
can vary with the position of the bit.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=9cm,y=.16cm]
\draw[gray!40] (0,-10) -- (1,-10) (0,-5) -- (1,-5) (0,4) -- (1,4);
\draw[->] (0,-11.9) -- (0,5.5);
\foreach \y in {-10,-5,0,4} {\node[left,font=\small] at (0,\y) {\y};}
\draw[->] (0,0) -- (1.05,0) node[right] {$w$};
\draw[thick,blue!60!black] plot coordinates {({0/48},-11.0997) ({1/48},-10.2849) ({2/48},-9.5057) ({3/48},-8.7515) ({4/48},-8.0241) ({5/48},-7.3236) ({6/48},-6.6486) ({7/48},-5.9968) ({8/48},-5.3706) ({9/48},-4.7683) ({10/48},-4.1842) ({11/48},-3.6188) ({12/48},-3.0749) ({13/48},-2.5475) ({14/48},-2.043) ({15/48},-1.5629) ({16/48},-1.1014) ({17/48},-0.6569) ({18/48},-0.2356) ({19/48},0.1688) ({20/48},0.5559) ({21/48},0.916) ({22/48},1.2582) ({23/48},1.5849) ({24/48},1.8891) ({25/48},2.1737) ({26/48},2.4433) ({27/48},2.6969) ({28/48},2.9285) ({29/48},3.1449) ({30/48},3.347) ({31/48},3.5213) ({32/48},3.673) ({33/48},3.8075) ({34/48},3.9255) ({35/48},4.0203) ({36/48},4.1002) ({37/48},4.1598) ({38/48},4.1846) ({39/48},4.1914) ({40/48},4.1831) ({41/48},4.1525) ({42/48},4.1018) ({43/48},4.0254) ({44/48},3.8999) ({45/48},3.7511) ({46/48},3.593) ({47/48},3.4313) ({48/48},3.2696)};
\foreach \x/\name in {.25/\tfrac14,.5/\tfrac12,.75/\tfrac34,1/1}
  {\draw (\x,0) -- (\x,-.23) node[below] {$\name$};}
\end{tikzpicture}
\caption{Certified rank lower bounds, in units of $10^{-3}$.
Late positions (small $w$) have a negative allowance. The integral
of the polygonal lower bound is positive.}\label{fig:ranks}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Consider a regular family with common absence mean $s=s_0$. By
\eqref{eq:budget} and the averaged fibre bound \eqref{eq:fiber},
the combined budget is at most zero. For a nonempty core,
Lemma~\ref{lem:rank} and \eqref{eq:twoavg} give a positive core
contribution, while each tail bit contributes at least the positive
coefficient in \eqref{eq:tailmargin} times $e_i$. For an empty core
the tail alone contributes a positive multiple of $H$. Both cases
give a contradiction when $H>0$. A one-member family has frequency one.

To use Theorem~\ref{th:regular} we need an open interval of excluded
frequencies. Keep the grid, the potentials and all rational plane
multipliers fixed. Substituting a nearby common $s$ in the cell test
of Appendix~\ref{app:rank} preserves the exact mean constraint
$\E X=s$. The plane coefficients are affine in $s$ and the feature
boxes are fixed. On each box the minimum of the real linear form over
the feature bounds is a minimum of finitely many affine functions of
$s$. Taking the minimum over all boxes and moment cells preserves
continuity of the node bounds.
Their trapezoidal mean is strictly positive at $s_0$, so it remains
positive in a neighbourhood of $s_0$. The tail coefficient is continuous
and positive there after shrinking the neighbourhood if necessary to
keep $1-s<0.385$. The same contradiction excludes every regular
common frequency in an open interval about $1-s_0$. The closure
in Theorem~\ref{th:regular} therefore gives $\uc>1-s_0$.
\end{proof}

\section{What each ingredient contributes}\label{sec:comparisons}
We give increments over $c_*$ in units of $10^{-6}$. First we measure
what a random cut can do with the baseline response. We then fix the
early observation and vary the global response on the core. Finally,
with the entire core certificate fixed, we change only the tail estimate.

\paragraph{A random projection with one threshold.}
Keep the independent union and the baseline response $f_0$ everywhere.
Discard the fibre square. In a uniform order of the core, stop at a
uniform cut and use only the threshold $u=0.670$ to price the early
posterior. This gives $\uc\ge c_*+0.000519=0.383404259966\ldots$
(Appendix~\ref{app:compare}). Sadhu and Ursin's average over subsets
gives $c_*+0.000092$ \cite{SU}. The difference is $427$ units.
In the one-threshold comparison the independent kernel and the
baseline local entropy inequalities are available throughout.

At the common mean $s=m-0.000519$ both the core and tail margins
are strict. Using the two potentials
of Lemma~\ref{lem:mart} in place of the single threshold and fitting
their nodes gives $585$ units with the same baseline response.

\paragraph{Which global response helps?}
There is a third candidate for the global core. For calibration, let
$t_Z=\E[\phi(X)\mid Z]$ and $A_Z=\E[A(X)\mid Z]$.
Integrating \eqref{eq:calibrated} and using
$\Var(t_Z)+2\operatorname{Cov}(t_Z,A_Z)\ge-\Var(A_Z)$ gives
\begin{equation}\label{eq:gc}
 g_c\ge P_0+qL(2t\E A-\E A^2).
\end{equation}

Denote the right side of \eqref{eq:gc} by $G_c(P)$. Write
$J_*^{cta}$ for the infimum in \eqref{eq:J} using the maximum of
all three minorants. This gives a coarser certificate for the same
frequency theorem.
\begin{proposition}\label{prop:finite}
For the responses and potentials of Appendix~\ref{app:rank}, at
$s=s_0$ the trapezoidal mean of certified lower bounds for
$J_*^{cta}(j/24;s)$ is greater than $4\cdot10^{-7}$.
\end{proposition}
Appendix~\ref{app:rank} gives the node bounds. This is the finite
rank proposition used in the Lean proof. For the two-response
argument the finer quadrature in \eqref{eq:twoavg} suffices.

The choice of global response takes place before summing over coordinates. To see why, consider a late posterior supported on
$x<y$ with mean $s_0=m-0.001636$. Its mass at $x$ is $(y-s_0)/(y-x)$.
Direct evaluation gives the following minorants, in nats, rounded to
four decimal places. Each example has $\E h(X)>0.17$.
\[
\begin{array}{c|rrr}
(x,y)&G_c&G_t&G_a\\ \hline
(0.43,0.99)  &\mathbf{0.0312}&0.0198&0.0224\\
(0.395,0.90) &0.0225&\mathbf{0.0343}&0.0143\\
(0.57,1)     &0.0076&0.0105&\mathbf{0.0111}
\end{array}
\]
Each response gives a strictly larger minorant than the other two
for at least one admissible one-coordinate law. To measure the effect over an entire rank average, we next
hold the mean fixed and vary the available responses.

In the common-mean model every column has absence mean
$s=m-d\cdot10^{-6}$. The posterior laws may vary across columns.
We keep the potentials, grids, $z,\mu,\lambda$, fibre square and tail
estimate fixed. Each row restricts the global core response to the
indicated subset of $G_c,G_t,G_a$. We refit the supporting planes at
$d=1636$ and check them on the same 153,600 intervals.

Table~\ref{table:responses} gives two readings of each certificate.
The last column evaluates all rows at $d=1636$: $R$ is the
trapezoidal mean of the certified rank lower bounds. A positive $R$,
together with the positive tail margin, contradicts the entropy
budgets at that common mean. The middle column gives the largest
integer $d\in[0,1636]$ at which the same planes pass the common-mean
scan of Appendix~\ref{app:compare}. A strict pass excludes an open interval about the tested common frequency
by the continuity argument in Section~\ref{sec:assemble}.
Theorem~\ref{th:regular} transfers each such exclusion to the universal
bound $\uc>c_*+d\cdot10^{-6}$. Thus the entries measure the strength
of the response choices in one and the same regular-family problem.

\begin{table}[htbp]
\centering
\caption{Global core responses in the common-mean model, $s=m-d\cdot10^{-6}$.
The middle column gives the largest passing scan value. The last column
gives the rank-average lower bound at the common benchmark in units
of $10^{-6}$ nats, rounded to the nearest $0.001$.}\label{table:responses}
\begin{tabular}{@{}lrr@{}}
\toprule
Global core responses & Common-mean $d$ & $10^6R$ at $d=1636$\\\midrule
Calibrated ($c$) & 1079 & $-3275.897$\\
Interpolated ($t$) & 1484 & $-718.002$\\
Arc ($a$) & 1138 & $-2897.096$\\\addlinespace
Calibrated and interpolated & 1632 & $-19.524$\\
Calibrated and arc & 1348 & $-1654.623$\\
Interpolated and arc & 1635 & $-0.682$\\
All three & 1636 & $0.652$\\
\bottomrule
\end{tabular}
\end{table}

The interpolated response alone reaches $d=1484$, the highest
single-response value in this common-mean scan. Relative to all three
responses, leaving out the calibrated, interpolated, or arc response
lowers the passing scan value by $1$, $288$, or $4$ units, respectively. The arc response is still used inside fibres in every row.
These are differences between achieved bounds on the 25-node grid.
On the 49-node grid, interpolated and arc together certify all $1636$
units. Thus the calibrated response, though locally best on the first
example, can be omitted as a global core choice at the stated frequency.
Its band estimate is still used to complete the arc response outside $J$.

\paragraph{How much does the clipped tail pay?}
Hold the full core certificate fixed. An alternative tail estimate
bounds the loss by a multiple of $e^2$ and uses $e\le z$. With
$\xi=\lambda-1/0.382$, the resulting coefficient of $e$ is
\[
        \lambda(2s-1)-m-2\mu(m-s)-\xi\,(0.46)z .
\]
Clipping removes the last deduction, $0.0087927261\ldots$ per unit
of tail entropy. At the target of Theorem~\ref{th:main} the two
coefficients are approximately $-0.00815716$ and $+0.00063557$.
The unclipped coefficient crosses zero at $d=1022.4989\ldots$.
At the common mean $s=m-0.001022$ the same core planes give a
rank average greater than $0.0009967$ on 49 nodes, using only
$e\ge z$ in the change-of-target test of Appendix~\ref{app:compare}. The unclipped estimate therefore
certifies $1022$ whole units with this core.
The clipped estimate certifies $1636$, a gain of $614$ units at
these parameters. Appendix~\ref{app:compare} derives the comparison.

\clearpage
\section{Sawin's coupling question and Frankl's conjecture}\label{sec:weight}
Sawin asked whether, for every nonconstant random subset $X$ of a
finite ground set with $\Pr(i\in X)<1/2$ for every $i$, there is a
coupling of two copies such that their union has greater entropy than
$X$ \cite[Question~9]{Sawin}. He observed that a positive answer would
imply Frankl's conjecture. We prove the converse. The argument works
at any threshold $0<\theta\le1/2$ and uses only finite distributions
and union-closed families.

\begin{theorem}\label{th:weighted}
For $0<\theta\le1/2$ the following statements are equivalent.
\begin{enumerate}
\item Every finite union-closed family with a nonempty member has
maximum frequency at least $\theta$.
\item Every nonconstant finite random set with all element frequencies
strictly below $\theta$ admits a coupling of two copies for which
$H(X_1\cup X_2)>H(X)$.
\end{enumerate}
At $\theta=1/2$, statement 1 is Frankl's conjecture and statement 2
is the assertion in Sawin's question.
\end{theorem}

\begin{proof}
For $2\Rightarrow1$, take the uniform law on a union-closed family
with all frequencies below $\theta$. Such a family has at least two
members, since a single nonempty member has an element of frequency
one. Every coupled union belongs to the family, and its entropy is
at most the entropy of the uniform law. This contradicts statement 2.

For $1\Rightarrow2$, write $\nu$ for the law of $X$. We first
characterize the laws for which the diagonal coupling maximizes
the entropy of the union. The diagonal coupling attains $H(X)$. If the support misses
$A\cup B$ for two of its members, take mass $d$ from each of the
diagonal pairs $(A,A),(B,B)$ and transfer it to $(A,B),(B,A)$.
The new union value gains $2d\log(1/d)+O(d)$ in entropy. If instead
$A\subsetneq B$ with $\nu(A)>\nu(B)>0$, the same transfer moves
output mass $d$ from $A$ to $B$, increasing entropy at derivative
$\log(\nu(A)/\nu(B))>0$. The remaining possibility is a union-closed
support with weights increasing weakly under inclusion. In that case
every union $Z$ of coupled copies lies in the support and contains
the first copy, so
$H(Z)\le-\E\log\nu(Z)\le-\E\log\nu(X)=H(X)$.

The remaining class of laws is the increasing-weight version of the
union-closed sets conjecture considered by Gowers \cite{Gowers}. We
compare these weights with ordinary counting.
Suppose the positive weights on a union-closed support $\mathcal A$
are rational. For $k$ divisible by their common denominator, take
all words in $\mathcal A^k$ of type $k\nu$ (letter $A$ occurs
$k\nu(A)$ times), and let $\mathcal U_k$ be their upward closure
inside $\mathcal A^k$. This is an ordinary union-closed family on
disjoint copies of the ground set. All words of that type have the
same product mass, and every word above them has at least that mass.
Thus for every event $E$ the uniform proportion of $\mathcal U_k$ in
$E$ is at most $\nu^{\otimes k}(E)/\nu^{\otimes k}(\text{type }k\nu)$.
The denominator is at least $(k+1)^{-|\mathcal A|}$ since there are at
most $(k+1)^{|\mathcal A|}$ types, and $k\nu$ is
a mode of the multinomial law. Indeed transferring a count from an
overfull letter to an underfull one only increases that law.

For each element, its empirical frequency under the product law
concentrates exponentially about its $\nu$-frequency. To see this,
if its mean is $p$ and the upper deviation is $\delta>0$, Markov's
inequality bounds the probability by
$[(1-p+pe^t)e^{-t(p+\delta)}]^k$, whose base has negative derivative
at $t=0$ and is below one for some $t>0$. The lower deviation is
identical after complementing the bit. The polynomial type cost
preserves convergence under uniform counting on $\mathcal U_k$.
Permutation symmetry makes the marginal in every copy equal to the
mean empirical frequency. All the finitely many marginals therefore
converge simultaneously to their $\nu$-values. Approximate real
increasing weights by increasing positive rational weights, then
normalize. By statement 1, every approximating family has a marginal
at least $\theta$. The maximum over the finitely many original
coordinates therefore converges to a value at least $\theta$. A law
whose marginals are all strictly smaller must admit one of the
strict entropy increases constructed above.
\end{proof}

\clearpage
\appendix
\section{Verification of the local entropy estimates}\label{app:local}
We give the analytic arguments for the endpoints and contacts and
the complete predicates for the remaining interval calculations.
All decimal endpoints and parameters below denote rationals.
For an interval $[a,b]\subseteq[0,1]$, enclose $h$ by the hull of
$h(a),h(b)$ and $L$ if $1/2\in[a,b]$. Use $u([a,b])=[u(a),u(b)]$,
since $u'(x)=2x[1+\tau(1-x)(1-2x)]\ge0$. In all the subdivisions
below split at the midpoint, choosing the longer side of a rectangle
(the second on ties). Subdivide whenever an interval evaluation leaves
the domain of a logarithm or a derivative. Accept a box when the stated lower bound is
nonnegative, using outward-rounded arithmetic. One hundred bits of
ball arithmetic suffice.

\subsection{The baseline response}
For $I=I_{f_0}=xy[1+\tau(1-x)(1-y)]$ we need
$h(I(x,y))\ge L\phi(x)\phi(y)$. We include the log-submodularity
argument of Sadhu--Ursin \cite{SU}. Put $a=\log h$. For $0<t<1/2$,
\begin{equation}\label{eq:logh}
                       -t a''(t)\ge(1+t)a'(t).
\end{equation}
Indeed, write $v=\log((1-t)/t)$ and $b=-\log(1-t)$ so $h=tv+b$.
After multiplying the difference by $h^2/t$ one obtains
\[
   \frac{v}{1-t}-tv^2+\frac bt
                 \left(\frac1{1-t}-(1+t)v\right).
\]
Since $1\le b/t\le1/(1-t)$, a lower bound is the smaller of
$1/(1-t)-tv^2$ and $1/(1-t)^2-tv^2-tv/(1-t)$.
Both are positive because $tv^2\le4/\mathrm e^2$,
$tv/(1-t)=v e^{-v}\le1/\mathrm e$ and $4/\mathrm e^2+1/\mathrm e<1$.

All of $I_x,I_y,I_{xy}$ are positive. Also
$I I_{xy}-I_x I_y=\tau x^2y^2$ and
$I I_{xy}/(I_x I_y)\le1+I$. For the last inequality the product
\[
 [1+\tau(1-x)(1-y)]
 [1+\tau(1-y)(1-2x)]
 [1+\tau(1-x)(1-2y)]
\]
must be at least $\tau$. When only one of $x,y$ exceeds $1/2$, at
most one factor is below one, and that factor is at least $1-\tau$.
When both exceed $1/2$, the product is at least $(1-\tau/2)^2$.
When neither does it is at least one. Now \eqref{eq:logh} gives
$\partial_{xy}a(I)=a''(I)I_x I_y+a'(I)I_{xy}\le0$ for $I<1/2$.
For $I\ge1/2$ use $a'\le0$ and $a''<0$. Integrate over the square
with opposite corners $(x,x)$ and $(y,y)$ and use symmetry. This
proves the required product inequality up to the boundary by continuity.

For the diagonal comparison write
\[
 D_x=(1-x)\big[(1+x)\log(1+x)+(1-x)\log(1-x)\big],
 \qquad W(x)=q h(u(x))-D_x .
\]
We have $D_x\le x^2$ by \eqref{eq:kernel} and $D_x\le2(1-x)L$ by
the displayed formula. For $x\le2^{-16}$, $u(x)\in[x^2,2x^2]$ gives
$h(u(x))\ge x^2\log(1/x^2)$. For $v=1-x\le2^{-16}$,
$1-u(x)=v(1+x-\tau x^2v)\in[1.8v,2v]$ gives
$h(u(x))\ge1.8v\log32768$. Since $q>0.23$, these prove $W\ge0$
on both end intervals. At the contact $r$ we have $u(r)=1/2$,
$D_r=qL$, and $D'_r=0$, since
$D'_x=-2[(1-x)\log(1-x)+x\log(1+x)]$. Thus $W(r)=W'(r)=0$.
On $[0.68,0.70]$ check
\[
 W''=q\left[h'(u)u''-\frac{(u')^2}{u(1-u)}\right]
        +2\left[\log\frac{1+x}{1-x}-1+\frac{x}{1+x}\right]>0.
\]
On $[2^{-16},0.68]$ and $[0.70,1-2^{-16}]$ enclose $W$ by
$W(c)+(x-c)W'([a,b])$ about $c=(a+b)/2$ and test positivity.
These three checks take 68 terminal intervals altogether. This
proves $0\le d\le qL\phi$. Checking
$0.8\phi+0.0675-h\ge0$ by direct subdivision of $[0,1]$
takes 781 intervals.

\subsection{Calibration and the arc}
For \eqref{eq:calibrated} two inputs outside the modified band use
the baseline inequality. Suppose $x\in[0.4,0.67]$ and
$0<y\le1/1024$. As $v$ goes from $f_0(x)$ to $f_c(x)$,
the derivative of $\sqrt{h(x^2+v^2)/L}$ is
$v h'(x^2+v^2)/\sqrt{Lh(x^2+v^2)}<1.55$, using
$x^2+v^2\in[0.16,1/2]$, $h(0.16)>0.43$ and $h'(0.16)<1.66$.
Thus $A_x\le0.90(f_c(x)-f_0(x))$. With $z=\log(1/y)>6.9$,
$xy\le I_{f_c}(x,y)\le y$, $f_0(y)\ge0.69y$, and
$h(v)\le v(1+\log(1/v))$ imply
\[
 f_0(y)h'(I_{f_c})\ge0.69y(z-0.01)
       \ge0.90y\sqrt{1.05(1+2z)}\ge0.90 L\phi_y .
\]
The middle inequality follows by squaring at $z=6.9$ and comparing
derivatives thereafter. Integrating the lower derivative bound for
$h$ between $I_{f_0}$ and $I_{f_c}$ proves \eqref{eq:calibrated}
in this strip. At $y=0$ both sides vanish. For the remaining region
split $x$ at $0.5$ and split $[1/1024,1]$ at $0.4,0.5,0.67$.
On each resulting rectangle use the response formula of that piece,
including both one-sided values at joins. Direct interval evaluation
of the difference in \eqref{eq:calibrated} takes 2,045 terminal boxes.

For \eqref{eq:arc}, first suppose $x,y\in J$. Taylor's theorem
gives $L-h(I)\le(1/2-I)^2/[2I(1-I)]$ for $I\le1/2$.
Let $S_k=\sum_{i=0}^{k-1}x^i y^{k-1-i}$. Dividing the squared
distance of the two kernel vectors by $(x-y)^2$ gives
$\sum_{k\ge2}(1-S_k)^2/[k(k-1)]$. Its tail from $k=20$ is at
least $(1-20\cdot0.695^{19})^2/19$, since $k\cdot0.695^{k-1}$
decreases there. Hence check on $J^2$ that
\[
 \frac{q(x-y)^2}{4I(1-I)}
 \left(1+\frac{(x+y)^2}{(f_a(x)+f_a(y))^2}\right)^2
 \le \sum_{k=2}^{19}\frac{(1-S_k)^2}{k(k-1)}
                       +\frac{(1-20\cdot0.695^{19})^2}{19}.
\]
The diagonal is now regular. Use $S_1=1$, $S_{k+1}=xS_k+y^k$.
This test and $B(x)<0.13$ take 47 boxes. The comparison gives
$q(L-h(I))\le\|v(x)-v(y)\|^2/2$ and hence the arithmetic-mean
minorant in Proposition~\ref{prop:local}.

If both points are outside $J$, set $\Phi_x=\sqrt{\phi_x^2+2\phi_x A_x}$.
The right side in \eqref{eq:calibrated} is at least $L\Phi_x\Phi_y$:
squaring reduces to $(\phi_x A_y-\phi_y A_x)^2\ge0$.
Now $(v(x),B(x))$ has norm $\sqrt{qL}\Phi_x$, so Cauchy--Schwarz
gives \eqref{eq:arc}. For $x\in J$ and $0<y\le1/4096$, put
$z=\log(1/y)$. By $D(x,y)\le xy$ and $xy\le I\le y$ we have
$qh(I)-D(x,y)\ge xy(qz-1)$. Since $A_y=0$ and $u(y)\le2y^2$,
$B(x)B(y)\le0.13y\sqrt{2q(1+2z)}$. The former bound dominates
at $z=\log4096$, $x\ge0.57$, and $(qz-1)/\sqrt{1+2z}$ is increasing.
Again $y=0$ gives equality.

For the remaining mixed boxes take $x\in J$ and $y$ in
$[1/4096,0.4],[0.4,0.5],[0.5,0.57],[0.695,1]$. Test
$K=qh(I)-D(x,y)\ge B_xB_y$ directly, or bound $K$ by its
midpoint value plus its interval gradient times the displacement.
For $0<x,y,I<1$ the first partial is
\[
  qh'(I)(y+f_a'(x)f_a(y))-h(y)
            -y\log\frac{y(1-x)}{1-xy},
\]
and the second is given by symmetry. This takes 652 terminal boxes.
For tight enclosures on $J$, evaluate $qL-D_x$ at the midpoint
with its interval derivative before taking the square root. For
$y\notin J$ intersect the direct range of $W$ with its centred
derivative range in the interior, using $W\ge0$. The tests include
the endpoint values for both adjacent formulae.

\subsection{The clipped tail}
In each end interval of width $2^{-16}$ the bounds used for $W$
also prove \eqref{eq:tailscalar} using only its last summand:
$6.5\le(3/4)3.7q\log(2^{32})$ at zero and
$6.5\cdot2L\le(3/4)3.7q\cdot1.8\log32768$ at one.
On the intervening interval test \eqref{eq:tailscalar} directly
using $0\le D_x\le x^2$. For $x<1/2$ the expression
\[
 D_x=(1-x)\{x[\log(1+x)-\log(1-x)]+\log(1-x^2)\}
\]
is convenient. Subdivision gives 763 terminal intervals. This
completes the local calculations.

\section{A finite calculation for the ranks}\label{app:rank}
We give one test for the two-response bound \eqref{eq:twoavg} and
the three-response comparison of Proposition~\ref{prop:finite}.
Its input consists of the two knot tables below and the four constants
$(s,z,\lambda,\mu)=(m-0.001636,0.17,2.73024,3.917801)$. The
posterior law $P$ can have arbitrary support.

\subsection{Replacing the unknown law by pointwise inequalities}
Split $t=\E\phi$ into cells $[a,b]$. Since $e\ge z$ and
$h\le0.8\phi+0.0675$, its range starts at $41/320$.
Subdivide $[41/320,0.83]$, $[0.83,0.997]$ and $[0.997,1]$ into
28, 144 and one equal interval, respectively, rounding the interior
breakpoints to the nearest multiple of $10^{-7}$ (ties to even).
For each node on the chosen rank grid the following test gives a lower
bound uniform over all $P$ with $a\le t\le b$.

Allocate $\rho$ units of $\mu$ to the table response, $\eta$ to
the arc, and $C=\mu-\rho-\eta$ to the band calibration, all
nonnegative. The main calculation sets $C=0$ and uses $w=j/48$.
Proposition~\ref{prop:finite} allows all three shares and uses
$w=j/24$. Put $H_w=(1-w)/2+\eta$, $Q=qL$. Choose
$u,v\in[0,1]$ as tangency points for the two squares, and
$\kappa,\ell_-,\ell_+\ge0$, $M_1\in\mathbb R$ as multipliers for the entropy,
the two ends of the moment cell, and the mean. The mean constraint is an equality, so its multiplier can have either sign. Let
\begin{align*}
 Z(x)&=(1,x,h,\phi,d,E+8,N+8,A,A^2,T,B)(x),\\
 c_0&=-8-M_1s+(\lambda+\rho)Qab+\kappa z+\ell_- a-\ell_+ b-Q\rho u^2-H_wv^2,\\
 c_1&=M_1,\qquad c_2=\lambda(2s-1)-2\mu(m-s)-\kappa,\\
 c_3&=-(\lambda+\rho)Q(a+b)-\ell_-+\ell_+,\qquad c_4=(\lambda+\mu-\eta)a,\\
 (c_5,c_6,c_7,c_8,c_9,c_{10})
    &=(w,1-w,2CQa,-CQ,2Q\rho u,2H_wv).
\end{align*}
Then $J(w,P)\ge\E[c\cdot Z(X)]$. Indeed replace every $P_0$
in \eqref{eq:choices}, \eqref{eq:gc} and \eqref{eq:residual} by $a\E d$, and
replace $t^2$ under its negative coefficient by $(a+b)t-ab$.
Use $t\E A\ge a\E A$ and the supporting lines
$(\E T)^2\ge2u\E T-u^2$ and $(\E B)^2\ge2v\E B-v^2$.
The mean adds the zero $M_1(\E X-s)$. Subtracting
$\kappa(e-z)+\ell_-(t-a)+\ell_+(b-t)\ge0$ gives the displayed coefficients.
The two shifts by eight cancel the constant $-8$.

\subsection{Knot data and continuous enclosures}
In Table~\ref{table:knots}, divide the first entry of each triple
by 200 and the other two by $10^7$. The first block gives the nodes
$(a_j,F_j,k_j)$ in Lemma~\ref{lem:mart}. The second block gives
$(x_j,f_j,T_j)$ for the interpolated response. Check
$0\le f_j\le\min(x_j,1-x_j)$ and
$h(x_i x_j+f_i f_j)\ge LT_iT_j$ at each of the
$59\cdot60/2$ unordered pairs including the diagonal. A zero
amplitude needs only nonnegativity of entropy.

\newcommand{\potrow}[3]{#1 & #2 & #3}
\newcommand{\resrow}[3]{#1 & #2 & #3}
\begin{table}[!htbp]
\centering\small
\caption{Integer input for the two potentials and the interpolated response.
Each block is read down its three groups of columns.}\label{table:knots}
\begin{tabular}{@{}rrr@{\qquad}rrr@{\qquad}rrr@{}}
\toprule
$200a_j$ & $10^7 F_j$ & $10^7 k_j$ & $200a_j$ & $10^7 F_j$ & $10^7 k_j$ & $200a_j$ & $10^7 F_j$ & $10^7 k_j$\\\midrule
\potrow{0}{0}{-17872383} & \potrow{114}{-310152}{-495612} & \potrow{139}{477131}{686520}\\
\potrow{10}{-987019}{-9590447} & \potrow{116}{-250681}{-432209} & \potrow{140}{499488}{713554}\\
\potrow{20}{-1448322}{-7270628} & \potrow{118}{-191067}{-323842} & \potrow{142}{522955}{736556}\\
\potrow{30}{-1671134}{-5551858} & \potrow{120}{-129285}{-215475} & \potrow{144}{584824}{881615}\\
\potrow{40}{-1735024}{-4263243} & \potrow{122}{-65335}{-107107} & \potrow{145}{614850}{848069}\\
\potrow{50}{-1668816}{-3707055} & \potrow{124}{-1690}{-2726} & \potrow{146}{637242}{872934}\\
\potrow{60}{-1548737}{-3180312} & \potrow{126}{60253}{95639} & \potrow{150}{664668}{886224}\\
\potrow{70}{-1384960}{-2833111} & \potrow{128}{122578}{191529} & \potrow{155}{739907}{954718}\\
\potrow{80}{-1184028}{-2071423} & \potrow{130}{185095}{284761} & \potrow{160}{834684}{1043354}\\
\potrow{90}{-1002470}{-2227711} & \potrow{132}{248407}{376374} & \potrow{170}{913088}{1074221}\\
\potrow{100}{-726519}{-833574} & \potrow{134}{312494}{466409} & \potrow{180}{868680}{965200}\\
\potrow{110}{-420185}{-763973} & \potrow{136}{377827}{555628} & \potrow{190}{1079156}{1135954}\\
\potrow{112}{-375193}{-669987} & \potrow{138}{443915}{643356} & \potrow{200}{0}{2103850}\\
\midrule
$200x_j$ & $10^7 f_j$ & $10^7 T_j$ & $200x_j$ & $10^7 f_j$ & $10^7 T_j$ & $200x_j$ & $10^7 f_j$ & $10^7 T_j$\\\midrule
\resrow{0}{0}{0} & \resrow{100}{5000000}{9777985} & \resrow{136}{2118817}{9999232}\\
\resrow{5}{250000}{1177160} & \resrow{105}{4750000}{9878114} & \resrow{138}{1896237}{9997902}\\
\resrow{10}{500000}{2131072} & \resrow{106}{4700000}{9893934} & \resrow{140}{1673658}{9995317}\\
\resrow{15}{750000}{2982790} & \resrow{108}{4600000}{9921624} & \resrow{142}{1451079}{9990862}\\
\resrow{20}{1000000}{3760858} & \resrow{110}{4500000}{9944697} & \resrow{144}{1228500}{9983791}\\
\resrow{25}{1250000}{4479088} & \resrow{112}{4400000}{9962814} & \resrow{145}{1117210}{9979008}\\
\resrow{30}{1500000}{5145532} & \resrow{114}{4300000}{9977114} & \resrow{146}{1005920}{9973232}\\
\resrow{35}{1750000}{5765302} & \resrow{115}{4250000}{9983000} & \resrow{148}{783341}{9958172}\\
\resrow{40}{2000000}{6317854} & \resrow{116}{4200000}{9987682} & \resrow{150}{560762}{9937455}\\
\resrow{45}{2250000}{6778781} & \resrow{118}{4100000}{9994930} & \resrow{155}{4314}{9851820}\\
\resrow{50}{2500000}{7201434} & \resrow{120}{3899451}{9997902} & \resrow{160}{0}{9709187}\\
\resrow{55}{2750000}{7588823} & \resrow{122}{3676871}{9999232} & \resrow{165}{0}{9506316}\\
\resrow{60}{3000000}{7943373} & \resrow{124}{3454292}{9999800} & \resrow{170}{0}{9230503}\\
\resrow{65}{3250000}{8267066} & \resrow{125}{3343003}{9999918} & \resrow{175}{0}{8863183}\\
\resrow{70}{3500000}{8561542} & \resrow{126}{3231713}{9999974} & \resrow{180}{0}{8375389}\\
\resrow{75}{3750000}{8828169} & \resrow{128}{3009134}{9999999} & \resrow{185}{0}{7717401}\\
\resrow{80}{4000000}{9068095} & \resrow{130}{2786554}{9999999} & \resrow{190}{0}{6789847}\\
\resrow{85}{4250000}{9282289} & \resrow{132}{2563975}{9999974} & \resrow{195}{0}{5326687}\\
\resrow{90}{4500000}{9471564} & \resrow{134}{2341396}{9999800} & \resrow{200}{0}{0}\\
\resrow{95}{4750000}{9636605} & \resrow{135}{2230106}{9999585} &  & & \\
\bottomrule
\end{tabular}
\end{table}

For $0\le j<200$, subdivide the span $[j/200,(j+1)/200]$ at
$(j+y^2(3-2y))/200$, $y=i/768$, $0\le i\le768$. This gives
153,600 closed boxes, aligned with every formula change. Compute
lower and upper enclosures of $Z$ on each box as follows.
Use the entropy enclosures of Appendix~\ref{app:local} and the
range $0\le d\le Q\phi$. Where $\phi>0$, intersect the latter with
$(h(x^2)+Q\phi^2-2xh(x))/\phi$ and, in the interior, the centred
range of $W$ divided by $\phi$. Evaluate $E$ by its interpolation
formula, $N$ by the minimum over its nodes, and $T$ by interpolation
on that span. Compute $A$ using the range of $h(2x^2)$ in the
linear band and the value $L$ in the circular band. For $B$ use
\eqref{eq:amplitude} with the centred range of $qL-D_x$ on $J$.
At a boundary of two pieces each formula is extended over the
closed span on its own side. In particular both one-sided values
are covered. Check $E+8,N+8\ge0$ and round the feature endpoints
outward to multiples of $10^{-7}$, retaining nonnegativity.

\subsection{Computing and checking the rank bounds}
Here is a reconstruction of the finite optimization that needs no
stored dual solutions. For each of the 173 moment cells at each rank node form the coefficient vector above. Maximize a common lower
bound $b_0$ for $c\cdot Z$ on the feature boxes. On a box with
endpoints $Z^-,Z^+$ the constraint is
\[
              b_0\le\sum_i\min(c_i Z^-_i,c_i Z^+_i).
\]
For any proposed $c$ the minimizing corner is explicit, so violated
corners can be added one at a time. The sole nonlinearities in
choosing $c$ are the two scalar supporting lines. One convenient
linear-program formulation uses two pairs $(v_1,v_2),(b_1,b_2)$
in place of $(\rho u,\rho u^2),(H_w v,H_w v^2)$. Require
$0\le v_1\le\rho$, $0\le b_1\le H_w$. The inequalities
\[
 v_2\ge 2t v_1-\rho t^2,\qquad b_2\ge 2t b_1-H_w t^2
\]
for all $0\le t\le1$ give the two quadratic epigraphs. To search
for a plane, start with finitely many $t$, solve the relaxation,
and add the tangents at $v_1/\rho,b_1/H_w$ (use zero for zero
weight). Check the resulting actual plane. Equivalently, use
$t=i/10^4$ for all $0\le i\le10^4$ and increase the two
right sides by $\rho/(4\cdot10^8)$ and $H_w/(4\cdot10^8)$.
Nearest-node rounding proves that these last finite linear
constraints imply the full epigraph inequalities. All rank bounds
below have been rounded down with room for this approximation.

The following test accepts a rational supporting plane. Write $L_j$ for a bound for the entire rank. A solver can stop
a cell as soon as it reaches the corresponding tabulated node bound.
\begin{quote}\small
For each rank node $w$ and each $[a,b]$, choose a feasible plane and round
its six multipliers and two tangencies to multiples of $10^{-6}$.
Check the nonnegative multipliers and the allocation of $\mu$, including
$\rho+\eta=\mu$ for the two-response test.
Compute each true coefficient $c_i$ by interval arithmetic and set
$C_i=\lfloor10^8\,\underline c_i\rfloor$. For each feature box form
the integer
\[
   D=\sum_{C_i\ge0}C_i(10^7Z^-_i)
            +\sum_{C_i<0}C_i(10^7 Z^+_i).
\]
Take the minimum of $D/10^{15}$ over the boxes and then over all
173 moment cells at this rank.
\end{quote}
These integer tests use only nonnegative features. They certify a
candidate independently of the optimization used to find it. Arbitrary
precision integers give the same sums as signed 64-bit arithmetic
after checking $\sum |C_i|\max(10^7 Z^+_i)<2^{63}$.

\begin{table}[htbp]
\centering
\caption{Two-response node bounds $10^7L_j$ for the main proof,
$w=j/48$. Read each column pair from top to bottom.}\label{table:fine}
\small\begin{tabular}{@{}rr@{\quad}rr@{\quad}rr@{\quad}rr@{\quad}rr@{\quad}rr@{\quad}rr@{}}\toprule
$j$ & $10^7L_j$ & $j$ & $10^7L_j$ & $j$ & $10^7L_j$ & $j$ & $10^7L_j$ & $j$ & $10^7L_j$ & $j$ & $10^7L_j$ & $j$ & $10^7L_j$\\\midrule
0 & -110997 & 7 & -59968 & 14 & -20430 & 21 & 9160 & 28 & 29285 & 35 & 40203 & 42 & 41018\\
1 & -102849 & 8 & -53706 & 15 & -15629 & 22 & 12582 & 29 & 31449 & 36 & 41002 & 43 & 40254\\
2 & -95057 & 9 & -47683 & 16 & -11014 & 23 & 15849 & 30 & 33470 & 37 & 41598 & 44 & 38999\\
3 & -87515 & 10 & -41842 & 17 & -6569 & 24 & 18891 & 31 & 35213 & 38 & 41846 & 45 & 37511\\
4 & -80241 & 11 & -36188 & 18 & -2356 & 25 & 21737 & 32 & 36730 & 39 & 41914 & 46 & 35930\\
5 & -73236 & 12 & -30749 & 19 & 1688 & 26 & 24433 & 33 & 38075 & 40 & 41831 & 47 & 34313\\
6 & -66486 & 13 & -25475 & 20 & 5559 & 27 & 26969 & 34 & 39255 & 41 & 41525 & 48 & 32696\\
\bottomrule\end{tabular}
\end{table}

The trapezoidal sum of Table~\ref{table:fine}, divided by 48
and with half weight at the endpoints (in the original units),
gives \eqref{eq:twoavg}.

\newcommand{\rankrow}[2]{#1 & #2}
\begin{table}[ht]
\centering
\caption{Three-response lower bounds $10^7L_j$ at ranks $w=j/24$.}\label{table:ranks}
\begin{tabular}{@{}rr@{\qquad}rr@{\qquad}rr@{\qquad}rr@{\qquad}rr@{}}
\toprule
$j$ & $10^7L_j$ & $j$ & $10^7L_j$ & $j$ & $10^7L_j$ & $j$ & $10^7L_j$ & $j$ & $10^7L_j$\\\midrule
\rankrow{0}{-110632} & \rankrow{5}{-41842} & \rankrow{10}{5559} & \rankrow{15}{33470} & \rankrow{20}{41832}\\
\rankrow{1}{-94918} & \rankrow{6}{-30748} & \rankrow{11}{12583} & \rankrow{16}{36730} & \rankrow{21}{41017}\\
\rankrow{2}{-80241} & \rankrow{7}{-20430} & \rankrow{12}{18890} & \rankrow{17}{39256} & \rankrow{22}{38999}\\
\rankrow{3}{-66486} & \rankrow{8}{-11014} & \rankrow{13}{24433} & \rankrow{18}{41003} & \rankrow{23}{35930}\\
\rankrow{4}{-53706} & \rankrow{9}{-2357} & \rankrow{14}{29285} & \rankrow{19}{41846} & \rankrow{24}{32696}\\
\bottomrule
\end{tabular}
\end{table}

The corresponding mean of Table~\ref{table:ranks} is
$41/80000000>4\cdot10^{-7}$. This proves Proposition~\ref{prop:finite}.

The accompanying source archive provides the six Python modules in
\texttt{anc/}, the node and rank tables in \texttt{anc/inputs.json},
and the fixed rational planes in \texttt{anc/planes.json}.
After installing the versions in \texttt{anc/requirements.txt}, running
\texttt{python anc/verify.py} checks all local interval comparisons,
reconstructs the feature enclosures, and verifies every fixed plane.
The input files also support verification independently of the manuscript.
The Lean 4 proof sources and the complete continuous certificate are
provided in the verification repository cited in the introduction.

\section{Checking the quantitative comparisons}\label{app:compare}
The programs and rational witnesses for Section~\ref{sec:comparisons}
are in the \texttt{comparisons/} directory of the verification
repository. We give the additional inequalities and the numerical
acceptance conditions here.

\paragraph{Single-threshold cut.}
Write $F_u(x)=(u-x)_+h(x)$. Because $\E[h(X)\mid Y]\le h(a)$, we have
$\E[(a-m)h(X)]\ge(u-m)e-\E F_u(a)$. The next-bit count of
Section~\ref{sec:prefix} thus gives the early and late contribution
$(u-m)(1-w)e-w\E F_u(X)$. Use $u=0.670$, $z=0.28$, $\mu=15$,
$\theta=0.382$, $\eta=0.32$, $\lambda=1/\theta+\eta$ and
$s_0=m-519\cdot10^{-6}$. This comparison uses the baseline
estimates of Sadhu and Ursin \cite[Sections 2, 4 and 5]{SU}. With
$p'=h'(r)$ write
\[
 b(x)=x-h(x)/p'-(r-h(r)/p')\phi(x),\qquad
 D_b=11/(1-1/(44qL)).
\]
For $g_0=U+qV_0-2se$ those estimates give $b\ge0$,
$g_0\ge t^2\E b/D_b$, and $\sqrt L\,t\le1.4e+2.5\sqrt{g_0}$.
Also $g_0\ge P_0\ge t\E d$ by \eqref{eq:residual}.
On $t\in[a,b']$ choose $0\le y\le\mu$. Then
\[
 \mu g_0+\lambda P_0\ge y a^2\E b/D_b+(\mu+\lambda-y)a\E d .
\]
Use $t^2\le(a+b')t-ab'$. Subtract nonnegative multiples of
$e-z,t-a,b'-t$ and add a multiple of the mean identity
$\E(X-s)=0$ with $s=s_0$. This gives a linear expression in
$1,x,h,\phi,F_u,b,d$ to check pointwise. Use ranks $j/16$, $0\le j\le16$, and
divide $[1/4,1]$ into 100 equal moment cells. The moment range
follows from $h\le0.8\phi+0.0675$. Check the rational planes on
$2^{16}$ intervals with endpoints $x=v^2(3-2v)$ at $v=i/2^{16}$.

For the $585$-unit check replace the threshold terms by
$w E(X)+(1-w)N(X)$ under the expectation in the core, with
$(z,\mu,\lambda)=(0.24,11.77,2.822)$.
The nodal weights and rational planes for this check are supplied in
\texttt{comparisons/}.

Write $D=\|\E v(X)\|^2$. For the single-threshold check the sharp independent-product inequality
\cite{Chase} gives $D_x\le\theta xh(x)$, so the two conditional
Cauchy--Schwarz bounds of Section~\ref{sec:prefix} imply
$D\le\theta\E[a h(X)]$. Also
$D\le qLt^2\le q(1.1)(1.96)ze+q(11)(6.25)g_0$ on a tail bit.
Charge $D/\theta$ to the fibre and use the second inequality for
$\eta D$. Since $\mu\ge\eta q(11)(6.25)$, the tail coefficient is
at least $\lambda(2s_0-1)-m-2\mu(m-s_0)-\eta q(1.1)(1.96)z$.

\paragraph{Restricted core responses.}
At $s_0=m-0.001636$ set the share $C$, $\rho$ or $\eta$ to zero for
each excluded response in the cell test of Appendix~\ref{app:rank}.
Fit the six multipliers and two tangencies subject to these restrictions,
allowing $|M_1|\le120$. Fix them for the target scan. Let $l_{ji}$ be
the checked pointwise lower bound at rank $j/24$ in moment cell $i$,
and $a_i$ its left endpoint. For the $x$-boxes $b$ use the outward
endpoints $h_b^-,\phi_b^+$ to set
\[
 e_i^-=\max\!\left(z,\max_{k=0,\ldots,32}\left\{
    \frac{k a_i}{8}+\min_b\left(h_b^--\frac{k}{8}\phi_b^+\right)
 \right\}\right).
\]
Each inner minimum gives the intercept of a line below $h(x)$ as a
function of $\phi(x)$. Taking expectations gives $e\ge e_i^-$.
For an integer $0\le d\le1636$ put $\delta=(1636-d)10^{-6}$.
In the plane formula only $c_0$ and $c_2$ change with the
common target $s$. Their combined contribution changes by
$\delta[2(\lambda+\mu)e-M_{1,ji}]$ when $s=s_0+\delta$.
Using $e\ge e_i^-$ gives the node bound
\[
  \min_i\left\{l_{ji}+\delta\,10^{-6}
  \left\lfloor10^6[2(\lambda+\mu)e_i^--M_{1,ji}]\right\rfloor\right\}.
\]
Report the largest grid value $d$ for which this common-mean rank
average is positive. The tail margin is positive throughout the scan,
so the tested budgets exclude a neighbourhood of the common mean
$s=m-d\cdot10^{-6}$ by continuity.

\paragraph{Unclipped tail.}
In addition to $D\le0.382\E[a h(X)]$, use
\[
 \sqrt{14D_x}\le\alpha\sqrt{13q h(u(x))}
        +\sqrt{(1-\alpha^2)\,0.46}\ h(x),\qquad \alpha=0.966 .
\]
For $x\le1/1024$ use $D_x\le x^2$ and
$h(u(x))\ge x^2\log(1/x^2)$. For $v=1-x\le1/1024$ use
$D_x\le2vL$ and $h(u(x))\ge1.8v\log512$. In both cases the first
summand suffices. On the intervening interval test the inequality by
midpoint subdivision with the diagonal enclosures in Appendix~\ref{app:local}.
Averaging and applying Cauchy--Schwarz gives
$14D\le13qLt^2+0.46e^2$, hence $D\le13g_0+0.46e^2$.
Decompose $\lambda D=D/0.382+\xi D$. The first term is paid by
the early mean, and $13\xi\le\mu$. Bounding $e^2$ by $ze$ gives
the unclipped coefficient in Section~\ref{sec:comparisons}.

\section{The two-element trace estimate}\label{app:two}
We give the four-cell calculation used in Proposition~\ref{prop:fixed}.
For a single element of frequency $p$, $G_S=d_1(p)$. Take a most
frequent element $i$. In the fibre where $i$ is absent there are
$(1-p)N>N/2$ rows and a nonempty member (the one-member case
has $p=1$). Choose an element $j$ of conditional frequency
$a\ge c_*$ there, by the empty-trace estimate. Write $t=p_j$ and
$\delta=P_{11}-pt=(1-p)(t-a)$ in their joint trace. Then
$c_*(1-p)\le t\le p$ and $\delta\le(1-p)(p-c_*)$.

Let $Q$ be the product of the two marginals and $K=p(1-p)t(1-t)$.
Splitting $\log P$ into $\log Q+\log(P/Q)$ gives
\[
 G_{\{i,j\}}=d_1(p)+d_1(t)+D_{\rm KL}(P\Vert Q)-\E_R\log(P/Q).
\]
To see that $D_{\rm KL}(P\Vert Q)\ge8\delta^2$, group the cells where
$P>Q$ and their complement separately. The log-sum inequality reduces the
claim to $D_{\rm KL}(\mathrm{Ber}(x)\Vert\mathrm{Ber}(y))\ge2(x-y)^2$,
which follows from the second derivative $1/[x(1-x)]\ge4$.
On the four cells $P/Q-1=\delta(u-p)(v-t)/K$. Under $R$ the
covariance of the two bits is $2(1-p)(1-t)\delta+\delta^2$,
and their mean increases are $p(1-p),t(1-t)$. Using $\log x\le x-1$,
we obtain
\[
 G_{\{i,j\}}\ge d_1(p)+d_1(t)-\delta+
               (8-2/(pt))\delta^2-\delta^3/K .
\]
On $[1/5,2/5]$ the derivative
$d_1'(t)=(1-2t)\log((1-t)/t)-1$ is negative, so $d_1(t)\ge d_1(p)$.
If $\delta=-v\le0$, then $0\le v\le pt$ and the correction is at
least $v-(2/(pt)-8)v^2$. Its minimum is at an endpoint. For
$pt\ge1/8$ it is nonnegative. For $pt<1/8$ it is at least $-1/32$
and $t<1/3$, while $d_1(1/3)-d_1(0.38)>1/32$.
If $\delta>0$, then $pt>1/12$, $K>1/36$, and $\delta<1/80$.
The loss is at most $\delta(1+16/80+36/80^2)<5\delta/4
\le(4/5)(p-c_*)$. Thus $G_{\{i,j\}}\ge2d_1(p)-(4/5)(p-c_*)$.
Finally $H(P)\ge h(p)\ge2pL>4m/5$ in this range. The first
assertion now gives \eqref{eq:twobits}.

\section{Exact regularization}\label{app:regular}
We prove Theorem~\ref{th:regular} in three steps. Keep one representative
from each distinct incidence column of the original family. This gives
a finite ground set and preserves the number of rows and every distinct column frequency. All products below use disjoint copies of this ground set.

\paragraph{Rare markers.}
Fix $\F$, let $N=|\F|$, and write $p=p(\F)\le b<1$.
The endpoint $b=1$ is realized by a one-member family. Thus
$N\ge2$ in the case to be proved. For a large integer $k$ let
$j_0=\lceil\log_N k\rceil$. To the product $\F^j$ on disjoint
ground sets add its top row with one new marker attached, keeping
the original top as well. This gives a union-closed family $B_j$.
The marker has frequency $q_j=1/(N^j+1)$, and a column formerly
of frequency $v$ has frequency $v+(1-v)q_j$. In
$B=\prod_{j=j_0}^k B_j$ the maximum frequency is
$P=p+(1-p)q_{j_0}$. There are $O_\F(k^2)$ columns and
$\log|B|=O_\F(k^2)$.

Set $b_k=\max(P,b)$ and $w_j=-\log(1-q_j)=\log(1+N^{-j})$.
For a column of frequency $v_i$ we want to OR it with independent
markers of total weight $L_i=\log((1-v_i)/(1-b_k))$. Take the
largest possible multiple of $w_{j_0}$ below $L_i$, then the
largest multiple of $w_{j_0+1}$ below the remainder, and continue.
Since $w_{j_0}=\Theta_\F(1/k)$ and $w_j/w_{j+1}\le N$ by concavity
of $\log(1+x)$, the list uses $O_{\F,b}(k)$ markers. Its total
weight $t_i$ satisfies $0\le L_i-t_i<w_k$. Using a separate
independent copy of $B$ for each marker, the OR has frequency
$\widehat p_i=1-(1-v_i)e^{-t_i}$. In particular
\[
                    0\le b_k-\widehat p_i\le e^{w_k}-1=N^{-k}.
\]
Apply this construction to all columns of $B$, including its markers.

\paragraph{The uniform law on the image.}
A map that preserves unions can merge rows, changing the uniform
law. To control this effect, let $d$ be the largest list length and
take $M=1+kd$ copies of $B$. For each original bit in each copy
output $k$ OR readings. All share that main bit, but their marker
lists use mutually disjoint other copies for this particular bit.
The same copies may be reused for other main bits. The map preserves
unions, so its image $G$ is union-closed. Decode each main bit
by the AND of its $k$ readings. A present bit decodes correctly.
For an absent bit each list masks it with probability
$1-e^{-t_i}\le b_k$, independently across the $k$ lists.
The probability of any error under the product law is therefore
$\epsilon_k\le M n_B b_k^k$, where $n_B$ is the number of columns
of $B$. Since $b_k\to b<1$, this decays exponentially.

The correctly decoded inputs have distinct images. In particular
$|G|\ge (1-\epsilon_k)|B|^M$. Take one representative input of
each image. Conditioning a uniform input on these representatives
gives the uniform image law, at total variation distance at most
$\epsilon_k$ from the original input law after mapping. Hence every
uniform image frequency lies within $N^{-k}+\epsilon_k$ of $b_k$,
and their spread $\Delta$ is at most $N^{-k}+2\epsilon_k$.
Both the number $n_G$ of image columns and $\log |G|$ are polynomial
in $k$.

\paragraph{Correcting integer counts.}
Suppose $G$ has $T\ge2$ rows, column counts $a_i$, and minimum
count $a_*$. Duplicate each column into a block of $2h$ by $h$
identical bits, $h=2+\lceil\log_2 T\rceil$. We will add complements
of small sets of bits inside individual blocks. To correct column $i$
we need an intersection-closed family of missing sets (including the
empty set) in which every bit occurs $r_i=a_i-a_*$ times.

For $r_i=0$ use only the empty set. Otherwise, on a horizontal line
of $h$ bits start with the singletons. Add all other nonempty
subsets in increasing order of size, one cyclic orbit at a time.
With the empty set this is always a down-set. Cyclic invariance gives
each bit the same degree. An orbit increases that degree by at most
$h$, and the final degree is $2^{h-1}\ge T$. Stop at the largest
step with degree $d_0\le r_i$, so $0\le r_i-d_0<h$. Copy these
patterns onto all $2h$ horizontal lines. On each vertical line add
the edges of a simple $(r_i-d_0)$-regular graph on $2h$ vertices.
Such a graph is obtained by cyclic distances
$1,\ldots,\lfloor(r_i-d_0)/2\rfloor$ and, if necessary, the antipodal
matching. Two distinct vertical edges, or an edge and a horizontal
pattern, meet in at most one bit. All singletons are present.
This proves intersection closure and gives every bit the required
degree. There are at most $2h^2 r_i$ nonempty missing sets,
by counting incidences.

For each nonempty missing set add its complement in the whole ground
set as a new row. Its union with an old row is itself or the full
top, since the old row uses whole blocks. Unions of new rows are
accounted for by intersections of missing sets, also across blocks.
Every new row is distinct from the old rows because it uses a proper
nonempty part of one block. If $M'$ rows are added, every bit now
occurs $a_i+M'-r_i=a_*+M'$ times. Moreover,
\[
                  M'/T\le 2h^2 n_G\Delta=o(1).
\]
The resulting common frequency tends to $b$. Retain one representative
from each class of identical incidence columns to make the family
separating. This preserves all rows, unions, and frequencies.

We have obtained every $b>\uc$ as a limit by choosing an original
family with $p(\F)\le b$. The closure contains $\uc$ by taking
$b\downarrow\uc$, and it is contained in $[\uc,1]$ by the definition
of the infimum. This proves Theorem~\ref{th:regular}.

\end{document}